\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,57,85}
\definecolor{marking}{RGB}{0,104,117}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Chirally cosmetic bandings of two-strand torus links},
pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Lens}[1]{L(#1,1)}
\newcommand{\sphere}{S^3}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Chirally cosmetic bandings of two-strand torus links\par}
\vspace{5pt}
{\large The case of $T(2,9)$ and distance-one surgeries on lens spaces\par}
\vspace{10pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalmath.org}{\texttt{mohan@atemporalmath.org}}}\\[3pt]
{\small 22 December 2026}
\end{center}
\begin{abstract}
For $n\ge3$, the only two-strand torus link $T(2,n)$ admitting a single
band surgery to its mirror is $T(2,5)$. In particular, no diagram of
$T(2,9)$ admits a single smoothing to its mirror, answering a question of
Livingston. A band at order nine would give a surgery trace with an
order-three character nontrivial on both ends. The boundary rho
invariants sum to six, but the signature defect has absolute value at
most two. Averaging over the nontrivial characters of the trace gives
a classification of distance-one surgeries from $\Lens{n}$ to $-\Lens{m}$
for positive noncoprime orders. A second proof uses cyclic branched
covers and linking forms. The order-nine case is also proved in
Lean~4, by means of a free threefold cover.
\end{abstract}

\sect{Results}\label{secresults}

Which two-strand torus links admit a single band surgery to their mirror?
Such a banding is \emph{chirally cosmetic}. We work with smooth unoriented
links and allow any representative. We start at $n=3$ since the unknot
and the unoriented Hopf link are amphicheiral.

For odd $n>1$, Moore and Vazquez \cite{MV} treated square-free orders
and Livingston \cite[\S5]{Liv} reduced the possibilities to $5$ and $9$.
For \emph{all} $n\ge3$, Wu and Yang \cite[Cor.~1.5]{WY} left only
$5,9,10$. Zekovi\'c found a band at five \cite[Fig.~20(a)]{Zek}.
We exclude nine and ten.

\begin{theorem}\label{main}
No single band surgery takes $T(2,9)$ to $T(2,-9)$. In particular,
no diagram of $T(2,9)$ has a single smoothing to its mirror.
\end{theorem}

Write $\Lens{r}$ for $+r$ surgery on the unknot, oriented as the
boundary of the disk bundle of Euler number $r$ over $S^2$. A minus sign
reverses orientation. Distance is the minimum geometric intersection
number of the filling slopes. We allow local surgery on an unknot in a ball.

Theorem~\ref{class} excludes three of the four pairs left open by Wu and
Yang \cite[Thm.~1.1, Rem.~1.2]{WY}, namely $(9,-9)$, $(10,-10)$ and
$(14,-10)$ in their signed notation. The coprime pair $(9,-5)$ lies
outside its scope.

\begin{theorem}\label{class}
Let $n\ge m>0$ and $\gcd(n,m)>1$. A distance-one surgery along a knot
in $\Lens{n}$ yields $-\Lens{m}$ if and only if
\[
                  (n,m)=(2,2),\ (5,5),\ (6,2),\ (6,3).
\]
For each common prime divisor $p$, such a surgery requires
$(p+1)(n+m)\le 12p$.
\end{theorem}

\begin{corollary}\label{mirror}
For $n\ge3$ a single band surgery takes $T(2,n)$ to $T(2,-n)$
if and only if $n=5$. No single band takes $T(2,14)$ to $T(2,-10)$.
\end{corollary}
\begin{proof}
By Section~\ref{band} a band from $T(2,n)$ to $T(2,-m)$ lifts to
a distance-one surgery $\Lens{n}\to-\Lens{m}$. For $m=n\ge3$,
Theorem~\ref{class} leaves only $n=5$. Zekovi\'c's explicit band
gives the converse \cite[Fig.~1(c)]{WY}. For $(n,m)=(14,10)$ the
prime $2$ would require $72\le24$.
\end{proof}

The trace is obtained from either end by attaching one 2-handle.
Thus each nontrivial character of the trace restricts nontrivially
to \emph{both} ends. We use this in Section~\ref{trace}.

\sect{From a band to two fillings}\label{band}

Take a link in $\mathbb R^3$ and compactify to $\sphere$. A band is
a smoothly embedded square meeting the link exactly along two opposite
edges. Replacing them by the other edges gives the band move. A crossing
smoothing is such a move \cite[\S1]{Liv}.

By the Montesinos trick \cite{Mon}, a band move on a link replaces
one rational tangle by another, and the double branched covers are
distance-one fillings of a common exterior \cite[\S4.1]{MV},
\cite[\S5.1, Fig.~10]{LMV}. We describe the marking. In a ball
around the band, the old and new tangles have the standard $0$ and
$\infty$ positions on the same four marked boundary points.

\begin{center}
\setlength{\unitlength}{1pt}
\newcommand{\frameboxbase}{%
  \linethickness{0.55pt}\color{gray}\put(0,0){\framebox(132,64){}}%
  \color{black}\linethickness{1.05pt}%
  \put(0,16){\circle*{4}}\put(0,48){\circle*{4}}%
  \put(132,16){\circle*{4}}\put(132,48){\circle*{4}}}
\begin{picture}(334,90)(-19,-16)
\put(0,0){\begin{picture}(132,64)
\frameboxbase
\put(0,16){\line(1,0){132}}\put(0,48){\line(1,0){132}}
\color{marking}\linethickness{1.6pt}
\put(0,0){\line(0,1){16}}\put(0,0){\line(1,0){132}}\put(132,0){\line(0,1){16}}
\put(66,8){\makebox(0,0){$\alpha$}}\color{ink}
\put(66,-11){\makebox(0,0){\small Before the band}}
\end{picture}}
\put(164,0){\begin{picture}(132,64)
\frameboxbase
\put(0,16){\line(1,0){33}}\put(0,48){\line(1,0){33}}\put(33,16){\line(0,1){32}}
\put(99,16){\line(1,0){33}}\put(99,48){\line(1,0){33}}\put(99,16){\line(0,1){32}}
\color{marking}\linethickness{1.6pt}\put(0,16){\line(0,1){32}}
\put(14,32){\makebox(0,0){$\beta$}}\color{ink}
\put(66,-11){\makebox(0,0){\small After the band}}
\end{picture}}
\end{picture}\\[3pt]
{\small The marked boundary arcs $\alpha$ and $\beta$ share the lower left endpoint.}
\end{center}

\paragraph{The two meridians.}
Each trivial tangle lifts to a solid torus, since the double cover
of a disk branched at two points is an annulus. Use the bridge disk from
the lower old strand to $\alpha$ and the disk from the left new strand
to $\beta$. In its own filling each disk lifts to two copies joined
along the strand, hence to a disk. We compare their boundary circles on
the common covering torus. The two marked arcs meet only at one branch
point, where they are opposite rays. In the chart $z\mapsto z^2$ their
lifts cross transversely once and there are no other intersections. Thus both circles are essential, and the
two meridian slopes have distance one.

\paragraph{The exterior and its orientation.}
In the exterior ball $E$ the common branch set $A$ consists of two
proper arcs and $c$ closed components. The complement retracts onto
the tangle exterior, so the $2+c$ meridians, one per component, form
a basis of $H_1(E\setminus A;\Z)$ \cite[\S3, pp.~5--6]{PSW}.
Both covering characters send each meridian to $1\in\Z/2$. The
identification of the covers extends across $A$ by the local square
model. Either lift preserves the orientation pulled back off $A$.

An ambient isotopy of $\mathbb R^3$ with jointly continuous inverses
extends over infinity, since the union of the inverse images of a
compact set over the time interval is compact. Its terminal map has
degree $+1$. Mirroring reverses orientation.

For all $r>0$ the double branched cover of $T(2,r)$ is $\varepsilon
\Lens{r}$ with a single sign $\varepsilon$ \cite[pp.~2--3, 5]{LMV}.
Thus a band from $T(2,n)$ to $T(2,-m)$ gives distance-one fillings
$\varepsilon\Lens{n}$ and $-\varepsilon\Lens{m}$. Surgery on the first
filling core gives the second filling. Reversing the whole trace if
necessary gives $\Lens{n}\to-\Lens{m}$.

\paragraph{Remark on smooth corners.}
Extend the square smoothly with injective differential and use normal
coordinates. At each corner the strand is a graph $(x,f(x))$ by
regularity, with $x=0$ at the corner and $f=0$ on the attaching side.
Take a smooth cutoff $\eta$ supported in the chart with $|x|<2\delta$,
equal to one near the graph for $|x|\le\delta$, with
$\|D\eta\|_\infty=O(1/\delta)$. On this support flatness gives
$\|f\|_\infty=o(\delta)$ and $\|Df\|_\infty=o(1)$.
Thus $(x,y)\mapsto(x,y-t\eta(x,y)f(x))$, $0\le t\le1$, differs
from the identity by $o(1)$ in $C^1$ and straightens the strand
by an ambient isotopy fixing the square. Use four disjoint supports.
Compactness keeps the rest of the link out of a sufficiently thin box.
Round the box away from the endpoints, then round the strands
relative to its boundary.

\sect{The boundary defect}\label{trace}

The trace $W$ of a distance-one surgery $\Lens{n}\to-\Lens{m}$,
$n,m>0$, adds one 2-handle to the upper end of $\Lens{n}\times[0,1]$.
Thus $\partial W=-\Lens{n}\sqcup-\Lens{m}$.

\begin{lemma}\label{quotient}
The outgoing first homology has presentation matrix
$A=\left(\begin{smallmatrix}n&k\\ k&a\end{smallmatrix}\right)$
for integers $a,k$ with $|na-k^2|=m$. Both ends surject on
$H_1(W;\Z)=\Z/d$, where $d=\gcd(n,k)$. Then $d\mid n,m$ and
every common prime divisor of $n,m$ divides $d$.
\end{lemma}
\begin{proof}
Present $\Lens{n}$ by unknot surgery. Isotope the attaching knot off
the filling core into the unknot exterior. In this $S^3$ diagram its
slope is $a\mu+\lambda$ up to sign by distance one, with $\lambda$
the preferred longitude. If the linking number is $k$, the longitude
relations give $A$ and $|\det A|=m$ \cite[\S2]{WY}. Hence $d\mid m$,
and any common prime divides $k^2$, thus $k$.

The handle kills $k$ times the incoming meridian generator, giving
$H_1(W;\Z)=\Z/d$. The dual handle has index $4-2=2$
\cite[\S5, p.~14]{DGK}, so the outgoing end also surjects.
Indeed its two diagram meridians map to $1,0$ modulo $d$. The second
bounds a disk in the handle and both rows of $A$ map to zero.
\end{proof}

At each end choose the unknot meridian in its own $+r$ surgery model,
keeping its class under orientation reversal. These choices are separate
from the diagram meridians of Lemma~\ref{quotient}.

\begin{lemma}\label{test}
Let $\chi$ be a nontrivial unitary character of $H_1(W;\Z)$ with values
$e^{2\pi i\theta},e^{2\pi i\phi}$ on the chosen incoming and outgoing
generators, $0<\theta,\phi<1$. Then
\[
 R(n,\theta)+R(m,\phi)=\sigma(W)-\sigma_\chi(W)\in\{-2,0,2\},
 \qquad R(r,t)=2rt(1-t)-1.
\]
\end{lemma}
\begin{proof}
Both restrictions have the order of $\chi$ by Lemma~\ref{quotient}.
Each twisted end is acyclic. Its finite deck group acts trivially on
the homology of the universal cover $\sphere$, and taking a character
summand over $\C$ is exact. Relative to the incoming end there is one
generator in degree two only. The pair sequence gives
$b_2(W)=\dim_\C H_2(W;\C_\chi)=1$. For both systems $H_1$ and $H_2$
of $\partial W$ vanish. By the pair sequence and duality the ordinary
rational and twisted Hermitian forms are nonsingular, each of signature $\pm1$.

Put $Y_r=S^3_{+r}(U)$ and use $L_{\rm T}$ for Toffoli's lens convention.
For a nontrivial $r$th root $\omega=e^{2\pi it}$, $0<t<1$, the unknot
signature vanishes. By \cite[Props.~4.30, 2.10 and Cor.~2.11]{Tof},
\[
\begin{aligned}
 \rho(Y_r,\omega)&=-\rho(L_{\rm T}(r,1),\omega)=-R(r,t),\\
 \rho(-Y_r,\omega)&=R(r,t)=R(r,1-t).
\end{aligned}
\]
Meridian reversal has no effect. We exclude $t=0$ from Corollary~2.11
as printed, since the trivial character has rho zero by definition.
The Atiyah--Patodi--Singer formula \cite{APS} in the convention of
\cite[Rem.~2.4, Thm.~2.6(ii)]{Tof} sums the two terms on
$-Y_n\sqcup-Y_m$ to give $\sigma(W)-\sigma_\chi(W)$.
\end{proof}

For $\Lens{6}\to-\Lens{3}$ \cite[Fig.~1(f)]{WY}, $d=3$. Both order-three
characters give $5/3+1/3=2$. A relative minus sign gives $\pm4/3$,
impossible for a signature defect.

\begin{proof}[Proof of Theorem~\ref{main}]
A band gives $n=m=9$ by Section~\ref{band}. Since $3\mid d$, choose
a character of order three. Each parameter is $1/3$ or $2/3$, so
each term is $18(1/3)(2/3)-1=3$. Lemma~\ref{test} would give
\[
             6=3+3=\sigma(W)-\sigma_\chi(W)\le2,
\]
a contradiction.
\end{proof}

\sect{Averaging over the trace group}\label{average}

\begin{proof}[Proof of Theorem~\ref{class}]
By Lemma~\ref{quotient}, $d>1$. For any $s>1$ dividing $d$, take the
$s-1$ nontrivial powers of a character of order $s$. On each end the
generator maps to a generator of $\Z/d$. Consequently the parameters
on each end run through $j/s$ for $1\le j<s$, possibly in different
orders. This includes powers of smaller order when $s$ is composite.
Since $\sum_{j=1}^{s-1} j(s-j)=s(s^2-1)/6$, the mean of the sums
in Lemma~\ref{test}, after reindexing each end separately, is
\begin{equation}\label{mean}
  \frac{1}{s-1}\sum_{j=1}^{s-1}
    \bigl(R(n,j/s)+R(m,j/s)\bigr)
  =\frac{(n+m)(s+1)}{3s}-2\le 2.
\end{equation}
Taking $s=p$ proves the prime bound. The full average uses $s=d$,
the order of the trace group. It is important that $d=\gcd(n,k)$.
The determinant relation alone need not give $d=\gcd(n,m)$.
For example $n=24$, $k=6$, $a=1$ give $m=12$ and $d=6$ at the
level of presentations.

For any nontrivial character at an end of order $r$, its parameter is
between $1/r$ and $1-1/r$. Thus $R(r,t)\ge 1-2/r$. Both orders are at
least two, so except at $(2,2)$ every sum is positive. Lemma~\ref{test}
forces every sum to equal two. With $s=d$, equality in \eqref{mean} gives
\[
                       \frac{n+m}{d}=\frac{12}{d+1}.
\]
The left side is an integer at least two, since $d$ divides both orders.
Thus $d+1$ divides $12$ and $3\le d+1\le 6$. The complete list is
\begin{center}
\begin{tabular}{ccl}
\hline
$d$ & $n+m$ & Candidates with $n\ge m$\\
\hline
$2$ & $8$ & $(6,2),\ (4,4)$\\
$3$ & $9$ & $(6,3)$\\
$5$ & $10$ & $(5,5)$\\
\hline
\end{tabular}
\end{center}
For $(4,4)$ we must have $d=2$, so $k\equiv2\pmod4$.
Then $4a-k^2=\pm4$ forces $a$ even. All entries of $A$ are even,
so its cokernel modulo two has dimension two, impossible for a
cyclic group.

For existence, the bands in \cite[Fig.~1(b,c,f), Rem.~1.2]{WY}
give $(6,2),(5,5),(6,3)$ respectively. At $n=6$ panel (b) gives
$T(2,2)$. A reflection of $\sphere$ commutes with the antipodal map,
so $\Lens{2}\cong-\Lens{2}$. Local $+1$ surgery on an unknot then gives
$(2,2)$, covered by $2-4=-2$ in \cite[Thm.~1.1(1)]{WY} but omitted
from their Corollary~1.4. Panel (c) is Zekovi\'c's example
\cite[Fig.~20(a)]{Zek}. The band in \cite[Fig.~3, right]{LMV} joins
$T(2,-6)$ to $T(2,3)$. Its mirror gives the pair in panel (f).
\end{proof}

\paragraph{Character labels at order five.}
The known band at five illustrates why the two ends were reindexed
separately in \eqref{mean}. The two possible values of $R$ are
$3/5$ and $7/5$. The two terms sum to two exactly when the second residue
is $\pm2$ times the first modulo five. Identical labels would
exclude this band.

\newpage
\sect{A second signature check}\label{caps}

We retain the distance-one reduction and Lemma~\ref{quotient}.
The following argument uses closed four-manifolds in place of the
boundary defect. For $r>0$ write $E_r$ for the oriented disk bundle
of Euler number $r$ over $S^2$.

\begin{lemma}\label{cover}
Let $W$ be a trace from $\Lens{n}$ to $-\Lens{m}$ as in
Lemma~\ref{quotient}, and let $p$ be a prime dividing both orders.
There is an oriented branched cover $f:X\to Y$ of closed four-manifolds
of degree $p$ with
\[
 b_2(X)=p+2,\qquad b_2(Y)=3,\qquad
 \sigma(X)=p\sigma(Y)-\frac{p^2-1}{3}\,\frac{n+m}{p}.
\]
\end{lemma}
\begin{proof}
The quotient $H_1(W;\Z)\to\Z/p$ defines a connected cover
$\widetilde W$ connected over each end. Orient it by pullback.
Its ends are lens spaces, hence rational homology spheres. Relative
to the incoming end the trace has one 2-handle, lifting to $p$ such
handles. The exact sequences of the pairs give $b_2(W)=1$ and
$b_2(\widetilde W)=p$.

Cap $W$ by $E_n$ and $E_m$ to form $Y$. For each $r=n,m$ choose a
Hermitian line bundle of degree $r/p$. Its $p$th tensor power has
degree $r$. On the unit disk bundles the map
\[
                  E_{r/p}\longrightarrow E_r,\qquad
                  v\longmapsto v^{\otimes p}
\]
restricts to a connected $p$-fold cover on the boundary. This agrees
with the trace cover up to isomorphism over the gluing, since a cyclic
group has a unique subgroup of index $p$. Make the two identifications
independently. Both boundary covers preserve orientation, so the lifts
of the orientation-reversing gluings also reverse boundary orientation.
Thus both upstairs caps retain their positive orientations.

In collar coordinates $t=1-|v|^p$ upstairs and $t=1-|w|$ downstairs
the map is a product. Gluing gives $f$ of degree $+p$. Conjugating
the restriction of a generator of the deck group of $\widetilde W$
by either boundary identification gives a nonidentity deck
transformation, since the action is free. The $p$ fiber rotations
exhaust the deck group of each connected boundary cover. The resulting
rotations $v\mapsto e^{2\pi i q_r/p}v$ with $p\nmid q_r$ extend over
the disk bundles and agree with the action on product collars.
The two exponents may differ.

Each cap adds one to $b_2$ by Mayer--Vietoris. The branch set consists
of two disjoint locally flat zero sections. The ramification surfaces
\emph{upstairs} have index $p$ and normal Euler numbers $n/p,m/p$.
The signature formula of Geske, Kjuchukova and Shaneson
\cite[Thm.~1]{GKS} gives the identity. See also Hirzebruch
\cite{Hir} for the smooth case.
\end{proof}

\paragraph{Order nine.}
For $n=m=9$, $p=3$, the two ramification spheres both have square
three. Lemma~\ref{cover} would force
\[
 3\sigma(Y)-\sigma(X)=\frac{9-1}{3}(3+3)=16.
\]
But the ranks give $|3\sigma(Y)-\sigma(X)|\le 3\cdot3+5=14$.
This proves Theorem~\ref{main} again.

\newpage
\sect{The prime bound and the fixed surfaces}\label{checks}

\paragraph{The bound from degree.}
For $u,v\in H^2(Y;\Q)$ the degree formula gives
\[
 \langle f^*u\smile f^*v,[X]\rangle
    =p\langle u\smile v,[Y]\rangle .
\]
By Poincar\'e duality the pullback is injective with nonsingular image
of signature $\sigma(Y)$, since $p>0$. Its orthogonal complement has
dimension $(p+2)-3=p-1$. Consequently
$|\sigma(X)-\sigma(Y)|\le p-1$. Applying Lemma~\ref{cover} gives
\[
 \frac{(p^2-1)(n+m)}{3p}
   =(p-1)\sigma(Y)+\sigma(Y)-\sigma(X)
   \le 3(p-1)+(p-1).
\]
Canceling $p-1$ yields $(p+1)(n+m)\le12p$.

\paragraph{Recovering the classification.}
Since $n+m\ge2p$, only $p=2,3,5$ are possible. The table gives all pairs
of positive multiples of $p$ allowed by the bound.
\[
\begin{array}{c|l}
 p & (n,m),\ n\ge m\\ \hline
 2 & (2,2),\ (4,2),\ (4,4),\ (6,2)\\
 3 & (3,3),\ (6,3)\\
 5 & (5,5)
\end{array}
\]
For $(4,2)$, $k$ is even, so $4a-k^2$ cannot be $\pm2$. For $(3,3)$,
$3\mid k$. For $(4,4)$, $k$ is even and $k\equiv2\pmod4$ contradicts
cyclicity as in Section~\ref{average}. Thus $n\mid k$ in either remaining
equal-order case. The integral shear $e_2\mapsto e_2-(k/n)e_1$ takes
$A$ by congruence to $\operatorname{diag}(n,\pm1)$.

The torsion linking form is represented by the negative inverse of
the surgery matrix modulo $\Z$ \cite[pp.~7--9]{Mou}. Moussard's matrix $A(L)$ is $-A$ in
our convention. The unimodular summand contributes nothing, so the outgoing linking form is isometric
to the incoming one. Orientation reversal negates it. An isometry
between the forms would give a unit $u$ with $u^2\equiv-1\pmod n$,
impossible for $n=3,4$. With the examples in Section~\ref{average},
this proves Theorem~\ref{class} independently of Lemma~\ref{test}.

\paragraph{Equivariant check at $n=m=9$, $p=3$.}
Use smooth surgery and bundle models with equivariant product collars.
The boundary identifications can be chosen smooth in dimension three.
Their lifts are then smooth. A single generator $g$ acts freely off
the zero sections and on each cap by $v\mapsto e^{\pm2\pi i/3}v$.
The two zero sections are its entire fixed set. The $G$-signature
theorem \cite[(6.11)--(6.12), pp.~581--582]{AS} gives
$e\csc^2(\theta/2)$ for a fixed surface of square $e$ and normal
rotation $\theta$. Indeed the linear term of $2\coth((x+i\theta)/2)$
is $x\csc^2(\theta/2)$. Either rotation contributes $3\cdot4/3=4$ per
sphere. For a $g$-invariant metric the eigenvalues on self-dual and
anti-self-dual harmonic forms have modulus one. Hence
$8=|\operatorname{Sign}(g,X)|\le b_2(X)=5$, again impossible.

\newpage
\sect{Comparison and scope}

\paragraph{The two-strand family.}
Wu and Yang \cite[Cor.~1.3--1.5]{WY} distinguish band moves, surgeries
to the reversed lens space and bandings to the mirror. Of the three
orders $5,9,10$ left by their Corollary~1.5 for $n\ge3$, ten can also be
excluded directly. A band would give $2\mid d$ by
Lemma~\ref{quotient}. The order-two character has value $-1$ on both
generators, so Lemma~\ref{test} would give
\[
              2R(10,1/2)=2(5-1)=8\le2.
\]
Corollary~\ref{mirror} uses the lift only for necessity. The knot
$T(2,5)$ also belongs to the family constructed by Ichihara, Jong
and Teragaito in the appendix to the low-crossing study by Barbensi,
Celoria and Ktenidis \cite[\S\S4, 6]{BCK}.

\paragraph{Distance-one surgeries.}
In the notation of \cite[Thm.~1.1 and Rem.~1.2]{WY} the target
parameter is $-m$. The prime bound excludes three of the four
pairs left unresolved in that version. The coprime pair $(9,-5)$
in case (6) is outside the argument.
\begin{center}
\begin{tabular}{crcrr}
\hline
Case & $(n,-m)$ & $p$ & $(p+1)(n+m)$ & $12p$\\ \hline
(7) & $(9,-9)$ & 3 & 72 & 36\\
(8) & $(10,-10)$ & 2 & 60 & 24\\
(9) & $(14,-10)$ & 2 & 72 & 24\\ \hline
\end{tabular}
\end{center}
The proof uses neither Yang's withdrawn argument \cite{Yang} nor
the result of Ito \cite{ItoOrig} affected by his erratum \cite{Ito}.

\paragraph{Livingston's two cases.}
Livingston \cite[v2, \S5, pp.~4--5]{Liv} uses a ribbon M\"obius band
for the connected sum of two copies of the knot. Writing the lens
order as $pn$, he specializes the Casson--Gordon calculation
\cite[pp.~187--188]{CG} in \cite[Cor.~10]{Liv}. At $p=n=3$ the
individual values in his convention are
\[
 -\sigma(\Lens{9},r\rho)=6r-2r^2-1=3\qquad (r=1,2).
\]
When both restrictions are nontrivial, the general Case~I inequality
on p.~4 would require $3+3\le4$. The numerical line on p.~5 uses
$3(1-1/3)-1$ for the first term in place of $2n(1-1/3)-1$, giving
$1+3=4$. This observation concerns the cited preprint version.
Case~II, with one restriction trivial, still gives $3\le3$.

For our trace $W$, \emph{both} boundary inclusions induce surjections
onto $H_1(W;\Z)$. This rules out a trivial restriction before we
estimate the defect. The two signature arguments share the
oriented trace and Lemma~\ref{quotient}. The second uses the branched
cover of Section~\ref{caps} independently of the rho formula.

\paragraph{Provenance and verification.}
The starting point was Livingston's question, formalized for
\href{https://github.com/lefttosolve2/open-math-agents/blob/8c8935520c16b573878d76502db168c89bd0b6a6/statements/arxiv-1809.07619.lean}{Left to Solve}
by \texttt{@myonlinecode1988}. AI systems, mainly OpenAI Codex and
Anthropic's Claude Opus~5.6, assisted with research, proofs,
computation, Lean development and writing. No human specialist has
reviewed the paper or the Lean proof.

\paragraph{The order-nine case in Lean.}
Lean~4 proves the negation of that formal statement \cite{Archive,PR}:
no smooth band on a smooth representative of $T(2,9)$ in $\mathbb R^3$
gives a set ambient isotopic to $T(2,-9)$. The proof caps the trace
differently from Section~\ref{caps}. Under the band hypothesis both ends
are closed so that the threefold cover extends without branching. This
gives a free
three-sheeted cover of closed oriented topological four-manifolds, with
signatures $s$ downstairs and $\widetilde s$ upstairs. A rank count
shows $8\le3s-\widetilde s\le16$. Signature is multiplicative for finite
covers of closed manifolds \cite[Prop.~22.26(ii)]{Ran}, so
$3s-\widetilde s=0$, a contradiction. Lean proves this equality for the
cover at hand. Cutting and gluing reduce it to a cover pulled back from
the cubing map of a circle.

All files were compiled from source and replayed in Lean's kernel. The
final theorem depends only on the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The homology and
duality library is adapted from Tau Ceti and Mathlib.
Theorem~\ref{class}, Corollary~\ref{mirror} and Lemmas~\ref{test}
and~\ref{cover} are not formalized.

\end{document}